\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,fancyhdr,xcolor}
\usepackage[hidelinks,bookmarksnumbered=true,pdftitle={Switching orders of polynomial paths at a transverse analytic crossing},pdfauthor={Atsuo Sadahiro},pdfsubject={QSPACE UNIVERSAL P1, v1}]{hyperref}
\definecolor{blueblack}{HTML}{163954}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\begin{document}
\noindent{\LARGE\bfseries\color{blueblack} Switching orders of polynomial paths\\[3pt] at a transverse analytic crossing}\par\medskip
\noindent{\large Atsuo Sadahiro}\par\bigskip
\noindent\textbf{Abstract.}
We study polynomial paths crossing the upper envelope of two transverse real analytic graphs. Fix the first coordinate to be $t$ and let the other two coordinates have degree at most $n\ge2$. If one graph has nonzero mixed and transverse quadratic coefficients in tangent coordinates, every odd contact order through $2n-1$ occurs. For a generic common height translation these are all the orders. A gap comparable to the squared positive excess then has maximal order $4n-2$. We characterize the translation coefficients admitting higher contact by a real sign test. Under properness, we locate unattained limits on the images of a single hyperplane. A weighted polynomial system tests properness uniformly over the remaining graph coefficients. We classify when it has nonzero real or complex solutions at degree six, the first degree at which these tests differ.
\par\smallskip\noindent{\small\textbf{Keywords.} Polynomial contact, upper envelopes, real analytic arcs, proper polynomial maps.}
\section{A fixed-coordinate contact problem}
Suppose that a decision changes when a path crosses the higher of two boundaries. A path tangent to their intersection can make the resulting gain extremely small. How far can a polynomial path delay the first nonzero term? The answer depends on whether the boundary is fixed or allowed to vary in higher orders.

Let $f_+,f_-$ be real analytic near $(0,0)$, with
\[
 f_i(t,y)=b_i y+C_i t^2+T_i ty+a_i y^2+O((|t|+|y|)^3),
 \qquad b_+>b_- .
\]
We assume $a_iT_i\ne0$ for at least one sign. These coordinates result from subtracting the affine tangent of the intersection in both dependent coordinates. Indeed the equality of heights defines $y=s(t)=O(t^2)$ by the implicit function theorem. The higher graph is $+$ for $y>s(t)$ and $-$ for $y<s(t)$.

For a common real analytic translation $h(t)=O(t^3)$ and real polynomials $y,z$ vanishing at zero, each of degree at most $n$, put
\[
 d_i(t)=f_i(t,y(t))+h(t)-z(t),\qquad d(t)=\max_i d_i(t).
\]
A switch means $d>0$ on one punctured side of zero and $d\le0$ on the other. Assume the gap $G$ vanishes for $d\le0$ and satisfies $c d^2\le G\le C d^2$ for $d>0$, with $0<c\le C<\infty$ locally. The gap law is an assumption throughout. Define $\nu$ by $G\asymp |t|^\nu$ on the positive-excess side. Write $\mathcal S_n(h)$ for the set of gap orders. The contact order below always refers to $d$ on the positive-excess side. No coefficient bound is imposed. We write $[t^k]$ for coefficient extraction.
\newpage
\section{The attainable orders}
\begin{thm}\label{main}
For every $n\ge2$ and every admissible $h$,
\[
 \{4j-2:1\le j\le n\}\subseteq\mathcal S_n(h)
 \subseteq\{4j-2:j\ge1\}.
\]
The order $4n-2$ can be realized on either prescribed graph satisfying $a_iT_i\ne0$, with that graph higher on both sides. Outside a proper algebraic subset of $(h_{n+1},\ldots,h_{2n})$, the first inclusion is an equality. Here $h_k=[t^k]h$.
\end{thm}
Here genericity is in a finite vector of translation coefficients for fixed graphs and fixed $n$. It gives no upper bound at an exceptional vector. Sections 2 and 3 prove the theorem. The second main question is which exceptional coefficients can be realized. Theorem~\ref{real} answers this for real completions. Theorem~\ref{closure} describes their limits under properness. Sections 7--13 treat properness. Appendix A checks Theorem~\ref{six} directly.

\paragraph{Relation to geometric contact.}
Floater \cite{floater} studies the approximation of conic segments by parametric polynomials with Hermite conditions. Bus\'e et al.\ \cite[Thm.~1.1]{flex} study high contact with lines as the point on a hypersurface varies. Here the crossing and first coordinate are fixed. Both remaining coordinates are polynomials, and one graph must dominate on the side of positive excess. The odd contact order and the exponent of the gap are distinct quantities.

\begin{lem}\label{odd}
At a switch, $\nu=2m$ for an odd positive integer $m$. If $m>1$, both $y'(0)$ and $z'(0)$ vanish.
\end{lem}
\begin{proof}
Orient the variable temporarily so that $d>0$ to the right. The analytic difference $d_+-d_-$ has constant sign there or vanishes identically. A single $d_i$ therefore realizes $d$ throughout a right neighborhood. This germ is positive there and nonpositive to the left, so its leading order $m$ is odd. The gap bounds give $\nu=2m$. If $m>1$, both derivatives $d_j'(0)$ are nonnegative from the left and their maximum is zero from the right. Hence $b_j y'(0)=z'(0)$ for both $j$, proving the claim.
\end{proof}

\paragraph{Scaling on a chosen graph.}
Order two follows from $y=0,z=-t$. For the other orders fix a graph with $aT\ne0$, suppress its index and absorb $h$ into $f$. Set $\sigma=1$ for $+$ and $-1$ for $-$. With $\epsilon>0$ let
\[
 t=\epsilon v,\quad X(v)=\sigma v^2+\sum_{j=3}^n x_j v^j,\quad
 y(t)=\epsilon X(t/\epsilon).
\]
Take $z$ to be the Taylor polynomial through order $n$ of $f(t,y(t))$. For fixed small $\epsilon$, the coefficient $\sigma/\epsilon$ of $t^2$ puts $y$ strictly on the chosen side of the intersection near zero on both sides. The neighborhood may depend on $\epsilon$.
\newpage
\subsection{Cancellation and lifting}
The expression
\[
 F(\epsilon,v,x)=\epsilon^{-2}\big(f(\epsilon v,\epsilon X(v))-b\epsilon X(v)\big)
\]
extends analytically across $\epsilon=0$. Completing the square gives
\[
 F(0,v,x)=(C-ac^2)v^2+aY(v)^2,\qquad
 Y=cv+X,\qquad c=T/(2a).
\]
We require zero coefficients of $v^{n+1},\ldots,v^{2n-2}$ and a nonzero coefficient of $v^{2n-1}$. Reversing the polynomial turns these conditions into constraints on the low degrees of a square.

Put $W(w)=w^nY(1/w)$ and $q_j=\binom{1/2}{j}$. Choose
\[
 \lambda=\frac{c q_{n-2}}{\sigma q_{n-1}},\qquad
 D=\frac{\sigma}{q_{n-2}\lambda^{n-2}},\qquad
 W(w)=D\sum_{j=0}^{n-1}q_j(\lambda w)^j.
\]
The coefficients at $n-2,n-1$ are $\sigma,c$ as required. The binomial series gives
\[
 W^2=D^2(1+\lambda w)\pmod {w^n}.
\]
Thus the required zeros correspond to degrees $2,\ldots,n-1$ of $W^2$, and the surviving coefficient of $F$ is $aD^2\lambda\ne0$.

\paragraph{Why the cancellations persist.}
Here the derivative is evaluated at $\epsilon=0$ with $W$ as above. Work in $\R[w]/(w^n)$. Differentiating the square map gives multiplication by $2W$, invertible since $D\ne0$. Projecting its output onto degrees $2,\ldots,n-1$ leaves a two-dimensional kernel. Varying $D,\lambda$ gives two vectors in that kernel, independent by their constant and linear coefficients. On the last two coefficients their Jacobian determinant is
\[
 D q_{n-2}q_{n-1}\lambda^{2n-4}\ne0 .
\]
Consequently the kernel intersects the variations fixing the last two coefficients only at zero. The remaining $n-2$ variables are precisely the reversed $x_3,\ldots,x_n$. Their square Jacobian for the cancellation equations of $F$ is invertible, since reversal and multiplication by $a$ preserve rank.

The analytic implicit function theorem now supplies $x_j(\epsilon)$ for all sufficiently small positive $\epsilon$. The coefficient at $2n-1$ stays nonzero by continuity. For $n=2$ the system is empty and the cubic coefficient at zero scale is $T\sigma$. Subtracting $z$ removes all terms through $n$ and rescaling preserves order. The odd leading power gives a switch of order $4n-2$. Repeating with each smaller degree bound gives the first inclusion of Theorem~\ref{main}. Lemma~\ref{odd} gives the second.
\newpage
\section{How many conditions does higher contact impose?}
Fix $n\ge2$ and even $M\ge2n$. Let $E_{n,M}\subset\R^{M-n}$ contain exactly those vectors $(h_{n+1},\ldots,h_M)$ admitting some analytic completion and a switch of order at least $2M+2$. Coefficients of $h$ through degree $n$ can be absorbed into $z$. Define
\[
 y_u(t)=\sum_{j=2}^n u_jt^j,\qquad
 P_i(u)=\left(-[t^k]f_i(t,y_u(t))\right)_{k=n+1}^M .
\]
These polynomial maps use only finite Taylor data. The entries of $P_i$ are the coefficients needed to cancel graph $i$ after truncating the translated height through degree $n$. Write $V_i$ for the complex Zariski closure of $P_i(\C^{n-1})$, the smallest complex algebraic set containing that image.
\begin{thm}\label{codim}
The complex Zariski closure of $E_{n,M}$ equals $V_+\cup V_-$. Each $V_i$ is irreducible, defined over the reals, and has dimension $n-1$ if $a_i\ne0$. In particular, when both $a_i\ne0$ the union has pure codimension $M-2n+1$. Under the single-graph hypothesis of Theorem~\ref{main} its dimension is still $n-1$.
\end{thm}
\begin{proof}
Lemma~\ref{odd} forces the tangent to vanish. The graph giving positive excess must agree with $z$ through degree $M$, so its coefficient vector belongs to $P_i(\R^{n-1})$.

Conversely, take $u_2>[t^2]s$ on $+$ or $u_2<[t^2]s$ on $-$. On this open half-space the chosen graph is strictly higher on both punctured sides. Set the prescribed coefficients to $P_i(u)$ and truncate $f_i+h$ along $y_u$ through order $n$ to obtain $z$. Choose $h_{M+1}$ to avoid the sole value canceling the next coefficient, and set all later coefficients to zero. The odd order $M+1$ gives the desired switch. A polynomial vanishing on this image pulls back to a polynomial vanishing on a real open half-space, hence identically. Taking the union proves the closure equality.

The image closure is irreducible because affine space is irreducible. Its ideal is stable under conjugation and generated by real polynomials by taking real and imaginary parts. Dimension is at most $n-1$. At $y_u=Lt^n$ the Jacobian on rows $k=n+i'$, $2\le i'\le n$, has entries
\[
 -[t^{n+i'-j}]\,\partial_y f_i(t,Lt^n),\quad 2\le j\le n .
\]
The exponent is at most $2n-2$, so these entries are affine in $L$. The linear coefficient matrix is lower triangular with diagonal $-2a_i$. For $a_i\ne0$ the determinant has leading term $(-2a_i L)^{n-1}$. The projected image contains an open set by the inverse function theorem, giving the matching dimension.
\end{proof}
\newpage
\section{An exact test for real height coefficients}
The closure in Theorem~\ref{codim} loses information about which graph is higher. We can recover that information using the first nonzero coefficient of a single difference. Retain even $M\ge 2n$. For $i\in\{+,-\}$ let $j$ be the other sign and put
\[
 A_i(t;u)=f_i(t,y_u(t))-f_j(t,y_u(t)).
\]
Define $D_i$ by the following test on $u\in\R^{n-1}$. Accept if all coefficients of $A_i$ through degree $M$ vanish. Otherwise accept precisely when the first nonzero coefficient is positive and its degree is even.

\begin{thm}[Real completion]\label{real}
One has
\[
 \boxed{E_{n,M}=P_+(D_+)\cup P_-(D_-).}
\]
Every vector in this set admits a polynomial translation of degree at most $M+1$ realizing order exactly $2M+2$. This gives a finite system of real polynomial equalities and sign tests with existential variables $u$.
\end{thm}
\begin{proof}
At an admissible switch choose $i$ realizing the excess on the positive-excess side. Then $d_i=O(t^{M+1})$ by the gap law, and the projected vector is $P_i(u)$. On that side $A_i\ge0$. On the other side $d_j\le0$ implies $A_i=d_i-d_j\ge d_i$. A first term of degree at most $M$ must therefore have positive sign on both sides. This argument is independent of which side has positive excess.

Conversely, prescribe $P_i(u)$ and take $z$ as the degree-$n$ truncation of the translated graph along the path. If $A_i$ has a positive even leading term through degree $M$, graph $i$ dominates on both sides. Choose $h_{M+1}$ so $[t^{M+1}]d_i=1$. If $A_i$ vanishes through degree $M$, both excesses vanish through that order. Choose $h_{M+1}$ large enough that both next coefficients are strictly positive. In either case setting the remaining coefficients to zero gives a switch because $M+1$ is odd.
\end{proof}

\paragraph{A real preimage on the wrong graph.}
Take $n=2$, $M=4$, $f_+=y+ty+y^2$ and $f_-=2ty+y^2$. The difference is $(1-t)y$. With $u=u_2$ the maps are
\[
 P_+(u)=(-u,-u^2),\qquad P_-(u)=(-2u,-u^2).
\]
Their admissible domains are $u\ge0$ and $u\le0$, respectively. The vector $(1,-1)$ lies on the first curve only at $u=-1$ and has no preimage on the second. It belongs to the real polynomial image and to the complex closure, yet no completion works.
\newpage
\section{Boundary cases and fixed translations}
\paragraph{Odd separation can invalidate a cancellation.}
Let $n=3$, $M=6$ and use $f_+=y+ty+y^2$, $f_-=ty+y^2$. The two maps coincide. For $y=u t^2+v t^3$ their common value is
\[
 (-(v+u^2),-2uv,-v^2).
\]
The vector $(-1,0,-1)$ forces $v=\pm1$, $u=0$ and then $v=1$. The graphs exchange dominance at degree three. Both tests reject this path. Even when the images coincide, the real completion set can be smaller.

\paragraph{A tie through the prescribed order.}
For the same graphs at $n=2,M=4$, $u_2=0$ gives the zero vector. With $y=z=0$ and $h=t^5$ both graphs agree along the entire path and a switch occurs. Requiring strict dominance would discard this vector, whose only preimage on either graph is zero.

\paragraph{A dimension drop.}
With $n=2,M=4$ set $f_+=y+ty+y^2+t^3$ and $f_-=0$. Then $V_+$ is the parabola $(-(1+u),-u^2)$ and $V_-$ is the origin, disjoint from the parabola even over $\C$. Both components contain admissible real data. Thus the single-graph assumption suffices for the dimension of the union but cannot guarantee purity.

\paragraph{A fixed translation can require arbitrarily many coefficients.}
Return to $f_+=y+ty+y^2$, $f_-=ty+y^2$. At $h=0$ the excess on either graph is a polynomial of degree at most $2n$, hence its odd leading degree is at most $2n-1$ at a switch. For $n=2$, fix any integer $K\ge4$ and choose odd $m>K$. Compare
\[
 h^0=-t^3-t^4,\qquad h^1=-t^3-t^4+t^m .
\]
They agree through degree $K$. For $h^0$ neither graph permits an odd leading degree above three. For $h^1$ the path $y=z=t^2$ gives $d=t^m$ and order $2m$. Thus no uniform finite truncation decides whether a fixed analytic translation admits order above six, even for this pair of graphs. Theorem~\ref{real} answers the different question in which the tail may be chosen.

\paragraph{Scope.}
The construction permits large polynomial coefficients. It imposes no cost bound and gives no uniform neighborhood for all constructed paths. Applying these statements to a fixed observation problem requires verification of the gap law and of the actual height coefficients.
\newpage
\section{One parameter for all degree bounds}
At $M=2n$ both image closures are proper. By Lemma~\ref{odd} the next possible order after $4n-2$ is $4n+2$. Theorem~\ref{codim} therefore finishes Theorem~\ref{main}. The closure condition is necessary. It does not decide real solvability, graph dominance or the higher coefficients of a fixed translation.

\begin{cor}
Fix any transcendental $\rho\in(0,1)$ and any admissible $h^0$. Put
\[
 h^{(p)}(t)=h^0(t)+\sum_{k=3}^{\infty}
 \big(\exp(p\rho^k)-1\big)\frac{t^k}{k!},\qquad p\in\R .
\]
For each $n$ only finitely many parameters can give additional orders. Outside a countable set, $\mathcal S_n(h^{(p)})=\{4j-2:1\le j\le n\}$ simultaneously for all $n\ge2$.
\end{cor}
\begin{proof}
The added series converges locally uniformly in both complex variables by the factorial denominator. Choose a nonzero real polynomial vanishing on $V_+\cup V_-$ for $M=2n$. The affine changes $X_k\mapsto h_k^0+(X_k-1)/k!$ preserve nonzeroness. Substitution $X_k=\exp(p\rho^k)$ turns distinct monomials into exponentials with distinct real exponents $\sum m_k\rho^k$ by transcendence. A nonzero sum of $r$ such terms has at most $r-1$ distinct real zeros. Divide by the lowest exponential, differentiate and apply Rolle's theorem inductively. Take the union over $n$.
\end{proof}

\paragraph{A uniform finite bound for each degree.}
For $M=2n$ every component of $P_i$ has ordinary degree at most $n$, since each factor $y_u$ costs at least two powers of $t$. Let $D$ be the least positive integer satisfying
\[
 \binom{D+n}{n}>\binom{nD+n-1}{n-1}.
\]
Such an integer exists by comparing polynomial degrees in $D$. Substitution by $P_i$ sends real polynomials of degree at most $D$ in $n$ variables to polynomials of degree at most $nD$ in $n-1$ variables. The displayed dimension inequality gives a nonzero kernel element for each graph. After the affine change in the proof, each has at most $\binom{D+n}{n}$ terms. Counting their real zeros separately bounds the number of exceptional parameters by
\[
 2\left(\binom{D+n}{n}-1\right).
\]
For $n=2$ one has $D=2$, giving ten. The estimate counts possible zeros and need not be sharp.

\paragraph{Why distinct exponents matter.}
If one allows $\rho=1$, then $h^0=0$ gives $h_k=(e^p-1)/k!$ for $k\ge3$. Take $f_+=y+ty+y^2$ and $f_-=ty+t^2y/4$. For every $p>0$, $y=-h_3t^2$ selects the lower-slope graph on both sides. With $z=0$, the cubic and quartic terms cancel since $h_4=h_3/4$, and $h_5>0$ yields order ten at $n=2$. This endpoint example shows that an arbitrary one-parameter family need not work. It leaves open which algebraic $\rho$ in the stated open interval also suffice.
\newpage
\section{When limits of attainable data fail}
The real set $E_{n,M}$ is semialgebraic by Theorem~\ref{real} and polynomial projection \cite[Cor.~2.4]{coste}. It need not be closed. There are two distinct reasons. For clarity, call $P_i$ proper over $\R$ if inverse images of compact sets are compact. For continuous maps between Euclidean spaces this says that unbounded input sequences cannot have bounded output sequences.

\begin{thm}[Threshold for loss of properness]\label{proper}
If $a_i\ne0$, the unrestricted real map $P_i$ is proper for $n=2,3$ and all even $M\ge2n$. For every $n\ge4$ and every such $M$, the same pair
\[
 f_+=y+ty+y^2,\qquad f_-=ty+y^2
\]
has a nonclosed common real image $P_+(\R^{n-1})=P_-(\R^{n-1})$. The real completion set is also nonclosed. In contrast, failure of closedness caused by graph selection alone is possible already at $n=2$.
\end{thm}
\begin{proof}
Drop the graph index and write $F_k=-P_k$ for the output of degree $k$. For $n=2$, $F_4$ is quadratic in $u_2$ with leading coefficient $a$. For $n=3$ write $u=u_2,v=u_3$. Expansion gives, for fixed constants $c_j$,
\[
 F_4=au^2+Tv+c_1u+c_0,\qquad
 F_6=av^2+O(1+|u|^3+|uv|+|v|).
\]
If $T=0$, bounded $F_4$ bounds $u$, then bounded $F_6$ bounds $v$. Otherwise bounded $F_4$ gives $v=-(a/T)u^2+O(1+|u|)$. An unbounded $|u|$ along a subsequence would give $F_6/u^4\to a^3/T^2\ne0$. This proves properness.

For the displayed pair put $y_L=Lt^2-L^{-1}t^n$, $L>0$. Graph $+$ dominates near zero. Discarding degrees through $n$ in $ty_L+y_L^2$ leaves
\[
 -L^{-1}t^{n+1}-2t^{n+2}+L^{-2}t^{2n}.
\]
The corresponding negative coefficient vectors belong to $E_{n,M}$ and converge to the vector represented by $2t^{n+2}$. A preimage would require $ty+y^2$ to have highest term $-2t^{n+2}$. This is impossible since every nonzero allowed $y$ has degree at least two and its square supplies the positive leading coefficient. Both graphs have the same projected map.

Finally set $n=2,M=4$ and subtract $t^3$ from the displayed $f_+$ alone. For $u=u_2>0$, $P_+(u)=(1-u,-u^2)$ tends to $(1,0)$ as $u\downarrow0$. The only preimage on $+$ is zero, where the difference is $-t^3$. The other map $(-u,-u^2)$ misses $(1,0)$. Theorem~\ref{real} excludes this limit.
\end{proof}
\newpage
\newpage
\section{A properness test in every degree}
Fix one graph, suppress its index, and retain only outputs $n+1,\ldots,2n$ for now. Write $F_k=-P_k$, $g(y)=f(0,y)-by$ and
\[
 Y_x(t)=\sum_{j=2}^n x_jt^j,\qquad
 H_k(x)=[t^k]g(Y_x(t)),\qquad
 R(u)=\max_{2\le j\le n}|u_j|^{1/j}.
\]
Only the coefficients $a_q=[y^q]g$ for $2\le q\le n$ enter $H$. A monomial from $t^p y^q$ contributing to $F_k$ has weight $k-p$ when $u_j$ has weight $j$. Thus $H_k$ collects the weight-$k$ terms.

\begin{thm}[Uniformity over the remaining coefficients]\label{uniform}
The following are equivalent for fixed $n$ and prescribed $a_2,\ldots,a_n$.
\begin{enumerate}
\item The only real common zero of $H_{n+1},\ldots,H_{2n}$ is the origin.
\item For every analytic graph with these pure coefficients, the map of the first $n$ outputs is proper over $\R$. This includes arbitrary terms involving $t$, subject to the normalization in Section~1.
\end{enumerate}
Under the first condition, each such graph satisfies
\[
 \max_{n<k\le 2n}|F_k(u)|\ \ge\ (m/2)R(u)^{n+1}
 \quad\text{if}\quad R(u)\ge\max(1,2C/m),
\]
where $m=\min_{R(x)=1}\max_k|H_k(x)|$ and $C$ is the largest sum of absolute coefficients of any $F_k-H_k$ in this block. In particular properness persists for every longer output list.
\end{thm}
\begin{proof}
The unit set is compact, so $m>0$ under the first condition. Put $R=R(u)\ge1$ and $x_j=u_j/R^j$. Then
\[
 |R^{-k}F_k(u)-H_k(x)|\le C/R.
\]
Choose a row attaining the maximum for $x$. This gives the bound and hence properness. Conversely suppose $H(x)=0$ for some nonzero real $x$. Take $f=by+\sum_{q=2}^n a_qy^q$. Along $u_j=L^jx_j$ all first-block outputs vanish, although $R(u)\to\infty$ as $L\to+\infty$. This graph may be paired with a distinct-slope graph satisfying the mixed and quadratic assumptions of Section~1.
\end{proof}
For a budget $B\ge0$ on these outputs, the inputs therefore satisfy
\[
 R(u)\le\max\{1,2C/m,(2B/m)^{1/(n+1)}\}
\]
whenever the test passes. The constants depend on the graph. The converse concerns the whole family and the first block only. The same threshold need not work for all graphs.
\newpage
\section{Why the test passes generically}
\begin{thm}\label{pencil}
For each $n\ge2$ the pure coefficient vectors for which $H$ has a nonzero complex zero form a proper algebraic subset. For any real analytic graph, adding
\[
 \lambda\,\frac{y^2}{1-y}
\]
gives a graph passing the test for all but finitely many real $\lambda$ at each fixed $n$. Outside one countable set of parameters the test passes simultaneously for all $n\ge2$ on both graphs if the same perturbation is applied to each.
\end{thm}
\begin{proof}
First take $g_*(y)=y^2/(1-y)$. Because
$(1-Y)^{-1}=1+Y+g_*(Y)$, a common zero would give a polynomial $Q$ of degree at most $n$, the truncation of $(1-Y)^{-1}$, satisfying
\[
 (1-Y)Q=1\pmod {t^{2n+1}}.
\]
The left side has degree at most $2n$. The identity is exact, so both factors are constant and $Y=0$. This works over $\C$ in every degree.

To see algebraicity explicitly put $x_j=z_j^j$. This substitution is surjective over $\C$ and turns the rows into ordinary homogeneous forms $B_k(z)$ of degrees $k$. With $S_d$ the space of homogeneous polynomials of degree $d$ in $z_2,\ldots,z_n$ (zero for $d<0$), consider
\[
 \bigoplus_{k=n+1}^{2n}S_{d-k}\longrightarrow S_d,
 \qquad (Q_k)_k\longmapsto\sum_k Q_k B_k .
\]
For $d>0$ a nonzero common zero prevents surjectivity by evaluation. Conversely, if only zero is common, the Nullstellensatz \cite[Thm.~10.34.1]{stacks} puts a positive power of each variable in the ideal of the forms. Every monomial of sufficiently high degree is then in that ideal. Taking homogeneous parts proves surjectivity for such $d$. Thus the bad set is the intersection of the rank-deficient loci over $d>0$, an algebraic set excluding the vector of all ones.

Choose a full-row minor nonzero at that vector. Its entries are linear homogeneous in the pure coefficients. Along the stated line its leading coefficient is the value of the minor at the all-ones vector, hence nonzero. Its finitely many roots contain every failure at this degree. Take the union over degrees and graphs.
\end{proof}
The perturbation depends on $y$. In contrast, the height translation $h(t)$ of Section~6 leaves all $H_k$ unchanged. Neither genericity argument tests a specified graph at parameter zero.
\newpage
\section{A scalar test at degree four}
\begin{cor}\label{quartic}
Let $n=4$ and write $g(y)=ay^2+cy^3+dy^4+O(y^5)$ with $a\ne0$. The two conditions of Theorem~\ref{uniform} hold precisely when
\[
 \boxed{4ad-5c^2\ne0.}
\]
In this case the complex common zero test also passes.
\end{cor}
\begin{proof}
For $Y=ut^2+vt^3+wt^4$ the four rows are
\begin{align*}
 H_5&=2auv,& H_6&=a(v^2+2uw)+cu^3,\\
 H_7&=2avw+3cu^2v,& H_8&=aw^2+3c(u^2w+uv^2)+du^4 .
\end{align*}
If $u=0$, rows six and eight give $v=w=0$. Otherwise rows five and six force $v=0$ and $w=-cu^2/(2a)$. Row seven vanishes and row eight becomes $(d-5c^2/(4a))u^4$. In the equality case $u=1$ gives a nontrivial real solution.
\end{proof}

\paragraph{The same pure terms can give opposite answers.}
Take $g=y^2$. For $f=by+ty+y^2$ Theorem~\ref{proper} shows failure of properness. Add the single term $t^5y$. At $M=8$ the four outputs before negation are now
\[
 2uv+w,\qquad v^2+2uw,\qquad 2vw+u,\qquad w^2+v.
\]
Suppose these are bounded along an unbounded sequence. If $|w|\to\infty$ along a subsequence, the last two rows give $v=-w^2+O(1)$ and $u=2w^3+O(|w|)$, so the first row divided by $w^5$ tends to $-4$, a contradiction. Bounded $w$ forces bounded $v$ and then bounded $u$. Thus the modified map is proper, although the scalar test fails for both graphs.

\paragraph{An explicit bound at the reciprocal series.}
For $g_*$ one can take
\[
 m\ge [n(n+1)n^{2n}]^{-1}.
\]
Indeed, let $R(x)=1$. Some coefficient of $Y$ has modulus one. The polynomial $1-Y$ has a complex root $\zeta$ with $|\zeta|\le n$: otherwise factoring into normalized linear factors bounds the modulus of each coefficient of positive degree $j$ strictly below $\binom nj n^{-j}\le1$ for $j\le\deg Y$. Put $Q=[(1-Y)^{-1}]_{\le n}$. The polynomial $(1-Y)Q-1$ has only degrees $n+1$ through $2n$. Each coefficient has modulus at most $(n+1)\max_k|H_k|$, by multiplying the omitted tail by $1-Y$ through degree $2n$. Evaluation at $\zeta$ gives the claim. This conservative estimate replaces a compact minimization by a closed formula.
\paragraph{What the bound controls.}
For $g_*$ the scalar expression is $-1$. For every graph passing the test, a bounded output search can be restricted to a compact box in the input coefficients using Theorem~\ref{uniform}. Obtaining a numerical box requires a certified positive lower bound for $m$. Moreover, the graph-selection condition can still exclude a limiting input, as the last example of Section~7 shows. Properness controls escape to infinity only.
\newpage
\newpage
\section{The degree-five test}
Fix real coefficients $g(y)=ay^2+cy^3+dy^4+ey^5+O(y^6)$ with $a\ne0$. Write $\Delta=4ad-5c^2$ and $\Gamma=4a^2e-7c^3$. The next result concerns the uniform guarantee of Theorem~\ref{uniform}, not the necessity of a test for any single graph.

\begin{thm}\label{five}
At $n=5$ the test passes if and only if
\[
 \boxed{(\Delta,\Gamma)\ne(0,0).}
\]
The criterion is identical over $\R$ and $\C$. When it fails, all nonzero common zeros are the coefficients of
\[
 Y(t)=u t^2-\frac{c}{2a}u^2t^4,\qquad u\ne0.
\]
\end{thm}
\begin{proof}
If $Y$ has order $r\ge3$, the first term of $g(Y)$ occurs at $2r$ between six and ten. Thus a nonzero solution has order two. Divide $Y$ by its leading coefficient $u$ and replace $g(y)$ by $g(uy)/(au^2)$. Denote its cubic, quartic and quintic coefficients by $b=cu/a$, $D=du^2/a$, $E=eu^3/a$. Put
\[
 Y/u=t^2+vt^3+wt^4+zt^5.
\]
The equations of degrees six and seven are
\[
 b+v^2+2w=0,\qquad 3bv+2vw+2z=0,
\]
so $w=-(b+v^2)/2$ and $z=-bv+v^3/2$. After substitution, rows eight and nine become
\[
 (4D-5b^2+5v^4)/4,\qquad
 -v(10b^2-8D+v^4)/2.
\]
Using the first zero in the second gives $-11v^5/2=0$. Consequently $v=z=0$, $D=5b^2/4$, and row ten reduces to $E-7b^3/4$. Undoing the normalization gives the two equations and the stated paths. Substitution proves sufficiency over either field.
\end{proof}

\paragraph{Passing at five after failing at four.}
The single series $g=y^2+2y^3+5y^4$ has $\Delta=0$ but $\Gamma=-56$. The degree-four test fails, whereas degree five passes. The output window moves with $n$, so the two assertions are compatible. Section~12 shows that this example fails again at every $n\ge6$.
\newpage
\section{An inverse-series description for every degree}
Let $K$ be $\R$ or $\C$. Take the formal series
\[
 \phi(y)=y\sqrt{g(y)/(ay^2)},\qquad
 \psi(s)=\phi^{-1}(s)=s+\sum_{j\ge2}b_js^j,
\]
where the square root has constant term one and the inverse is compositional.

\begin{thm}\label{gap}
A nontrivial common zero over $K$ exists exactly when there are an integer $2\le r\le\lfloor n/2\rfloor$, a scalar $u\in K\setminus\{0\}$ and a polynomial $q$ with $q(0)=1$, $\deg q\le n-2r$, such that
\[
 [t^k]\psi\big(u t^r\sqrt{q(t)}\big)=0,\qquad n<k\le2n-r.
\]
The path is the degree-$n$ truncation of this series. All common zeros arise in this way.
\end{thm}
\begin{proof}
If $Y$ has order $r$ and leading coefficient $u$, then $2r>n$ is impossible since the nonzero leading term of $g(Y)$ would be in the tested range. Otherwise the equations give
\[
 \phi(Y)^2=u^2t^{2r}q(t)+O(t^{2n+1})
\]
by truncation through $n$. The sum of $\phi(Y)$ and $ut^r\sqrt q$ has order $r$ and leading coefficient $2u$. Factoring the difference of squares shows their difference is $O(t^{2n+1-r})$. Applying $\psi$ preserves that estimate, giving the claimed gap. Conversely the gap gives the same estimate after applying $\phi$ to the truncation. Squaring recovers the displayed identity and all required zeros.
\end{proof}

\paragraph{Persistence of the quartic obstruction.}
Direct inversion gives
\[
 b_2=-c/(2a),\quad b_3=-\Delta/(8a^2),\quad
 b_4=-c^3/a^3+3cd/(2a^2)-e/(2a).
\]
When $\Delta=0$, $b_4=-\Gamma/(8a^3)$. Take $r=\lfloor n/2\rfloor$, $q=1$ and $u=1$. For even $n=2r\ge4$ the only multiple of $r$ in the gap is $3r$. For odd $n=2r+1\ge7$ its upper end is $3r+2<4r$, again leaving just $3r$. Thus $\Delta=0$ forces failure at four and at every degree from six onward. At five the gap includes both $3r$ and $4r$. Theorem~\ref{five} rules out repairs by nonconstant $q$ there. At higher degrees other paths can also cause failure.
\newpage
\newpage
\section{Complete classification at degree six}
Use the inverse series of Theorem~\ref{gap}. Write $A=b_3$, $B=b_4$, $C=b_5$ and $W=16C/21$. These are real. We say the test fails over a field if the six weighted rows have a nonzero common zero over that field. Define
\begin{align*}
 U&=4B^2+24A^3-AW,& V&=2B(W+8A^2),\\
 Z&=AV^2-2BUV+WU^2.&&
\end{align*}

\begin{thm}\label{six}
Let $a\ne0$. At $n=6$ the complex test fails exactly on the union of
\[
 \begin{array}{ll}
 \mathrm{I}.& A=0,\\
 \mathrm{II}.& A\ne0,\quad Z=0,\\
 \mathrm{III}.& A\ne0,\quad B^2=100A^3,\quad W=388A^2 .
 \end{array}
\]
Here $Z=57526848\,z^{16}$ in III with $z=-B/(10A)$, so II and III are disjoint. The real failure set is this union with precisely the following subset removed:
\[
 \boxed{A>0,\qquad B=0,\qquad W=24A^2.}
\]
Six is the smallest degree bound at which the tests can differ.
\end{thm}

\paragraph{Computing the inputs.}
Let $g(y)/a=y^2+\gamma y^3+\delta y^4+\eta y^5+\theta y^6+O(y^7)$.
Matching coefficients in $g(\psi(s))/a=s^2$ gives
\begin{align*}
 A&=5\gamma^2/8-\delta/2,\qquad
 B=-\gamma^3+3\gamma\delta/2-\eta/2,\\
 C&=231\gamma^4/128-63\gamma^2\delta/16+7\delta^2/8
       +7\gamma\eta/4-\theta/2.
\end{align*}
Only the six-jet is needed. Conversely, one can prescribe $A,B,C$ by taking $\gamma=0$, $\delta=-2A$, $\eta=-2B$, $\theta=7A^2-2C$.

\paragraph{Reduction to two starting orders.}
In Theorem~\ref{gap}, order three forces $q=1$. The only row in the gap that can be nonzero is degree nine, with coefficient $Au^3$. This accounts for I, with a real solution whenever $A=0$. For the rest assume $A\ne0$. At order two write
\[
 q=(1+vt)^2+pt^2,\qquad
 \alpha=Au^2,\quad\beta=Bu^3,\quad\chi=Cu^4,\quad s=v^2.
\]
Here $u$ is any nonzero leading coefficient over the field in question. In particular, its sign has not been fixed in the real problem.
\newpage
\subsection{Elimination for paths starting at order two}
The gap consists of degrees seven through ten. Divide $\psi(ut^2\sqrt q)$ by $u$. The term involving $b_2$ has degree at most six. The remaining terms contributing to the gap are
\[
 t^2\sqrt q+\alpha t^6 q^{3/2}+\beta t^8 q^2+\chi t^{10}q^{5/2}.
\]
Denote their coefficients by $L_k$. Expansion gives
\begin{align*}
 L_7&=v(24\alpha+3p^2-4ps)/8,\\
 L_8&=(24\alpha p+48\alpha s+16\beta+p^3-12p^2s+8ps^2)/16,\\
 L_9&=v(24\alpha p+16\alpha s+64\beta-5p^3+20p^2s-8ps^2)/16,\\
 L_{10}&=\chi+3\alpha p^2/8+2\beta(p+3s)\\
 &\hspace{12mm}-(5p^4-120p^3s+240p^2s^2-64ps^3)/128.
\end{align*}

\paragraph{The case $v\ne0$ gives III.}
The first two rows vanish exactly when
\[
 \alpha=p(4s-3p)/24,\qquad\beta=p(p-s)(p+8s)/8.
\]
Row nine becomes $13pv^3(9p-8s)/24$. Since $\alpha\ne0$, we must have $p=8s/9$. Substituting in the last row gives the following necessary and sufficient values:
\[
 (\alpha,\beta,\chi)=
 (4s^2/81,-80s^3/729,2716s^4/2187).
\]
Writing $z=2s/(9u)$ yields $A=z^2$, $B=-10z^3$, $W=388z^4$. Conversely, under III take $z=-B/(10A)$, $v=1$, $p=8/9$, $u=2/(9z)$. These choices are real, and all four rows vanish. The freedom in $u$ allows either sign of $B$.

\paragraph{The case $v=0$ gives a cubic and a quadratic.}
Here rows seven and nine vanish automatically. Set $x=p/u$. Row eight is equivalent to $P(x)=0$, and row ten, after using row eight to reduce $x^4$, is equivalent to $Q(x)=0$, where
\[
 P(x)=x^3+24Ax+16B,\qquad Q(x)=Ax^2+2Bx+W .
\]
Indeed $L_{10}/u^4=C+3Ax^2/8+2Bx-5x^4/128$ reduces to $21Q(x)/16$. Conversely, any common root gives a solution by setting $u=1,p=x,v=0$. Theorem~\ref{gap} reconstructs the path by truncation in both cases.
\newpage
\subsection{The exact real exception}
For $A\ne0$, division without denominators gives
\[
 A^2P(x)=(Ax-2B)Q(x)+Ux+V.
\]
If $U\ne0$ the only possible common root is $-V/U$, which is real. Substitution into $Q$ gives $U^2 Q(-V/U)=Z$. If $U=0$ then $Z=AV^2$, so $Z=0$ forces $V=0$ as well. In this last case $Q$ divides $P$, and there is always a complex common root. Thus II is precisely the complex condition for the $v=0$ case.

\paragraph{When are both roots nonreal?}
Suppose $U=V=0$. If $B\ne0$, then $W=-8A^2$ and $B^2=-8A^3$. The discriminant $4(B^2-AW)$ is zero, so a real root exists. If $B=0$, then $W=24A^2$, and $Q=A(x^2+24A)$. Both roots are nonreal exactly when $A>0$. In that event III is impossible. This proves the exception claimed in Theorem~\ref{six}. For $n=2,3$ the leading term of $g(Y)$ already lies in the tested range for every nonzero path. Corollary~\ref{quartic} and Theorem~\ref{five} give agreement at four and five. The following example proves actual separation at six. \hfill$\square$

\paragraph{A complex solution with no real counterpart.}
For $g=y^2-2y^4-56y^6$ we obtain $(A,B,W)=(1,0,24)$. With $p^2=-24$,
\[
 Y=t^2+(p/2)t^4+4t^6,\qquad
 g(Y)=t^4+pt^6+O(t^{13}).
\]
No nonzero real path solves the six equations. Thus the real properness guarantee of Theorem~\ref{uniform} survives even though the complex test fails.

\paragraph{Why III must be retained.}
The choice $(A,B,W)=(1,-10,388)$ gives $U=36$, $V=-7920$ and $Z=57526848$. It is missed by I and II. For example, take
\[
 g=y^2-2y^4+20y^5-\tfrac{2023}{2}y^6.
\]
The reconstruction in Section~13.1 uses $u=2/9$, $v=1$ and $p=8/9$. Testing only even paths would lose this real solution.

\paragraph{Scope.}
The classification concerns the first six outputs, degrees seven through twelve, for all choices of mixed coefficients as in Theorem~\ref{uniform}. Failure of the uniform guarantee leaves the properness of a specific mixed graph undecided.
\newpage
\newpage
\section{Which limiting data are attainable?}
We return to the switch problem. Theorem~\ref{codim} describes an algebraic closure. For a distance calculation the relevant object is the ordinary Euclidean closure. Let $s_2=[t^2]s(t)$ be the quadratic coefficient of the intersection in Section~1 and set
\[
 K_+=\{u:u_2\ge s_2\},\qquad K_-=\{u:u_2\le s_2\},
 \qquad J=\{u:u_2=s_2\}.
\]
\begin{thm}[Euclidean closure]\label{closure}
If both real maps $P_i$ of Section~3 are proper, then
\begin{align*}
 \overline{E_{n,M}}&=P_+(K_+)\cup P_-(K_-),\\
 \overline{E_{n,M}}\setminus E_{n,M}
 &\subseteq P_+(J)\cup P_-(J).
\end{align*}
For every target vector $h^\ast\in\R^{M-n}$,
\[
 \operatorname{dist}(h^\ast,E_{n,M})
   =\min_{i\in\{+,-\}}\ \min_{u\in K_i}\|P_i(u)-h^\ast\|_2 .
\]
\end{thm}
\begin{proof}
The height difference is $(y-s(t))$ times a positive analytic unit by the slope inequality. Hence $\operatorname{int} K_i\subseteq D_i\subseteq K_i$, with $D_i$ from Theorem~\ref{real}. Approximating a boundary point from the interior shows $P_i(K_i)\subseteq\overline{P_i(D_i)}$. Conversely, if images of admissible inputs converge, properness gives a convergent subsequence of those inputs. Its limit lies in $K_i$. This proves the equality and confines every unattained limit to the images of $J$.

Distance is unchanged by closure. A nearest point exists by restricting a minimizing sequence to a closed bounded ball. The first equality supplies an input in one of the two half-spaces for that point. The minimum is over the half-spaces, so it need not be attained by an admissible input.
\end{proof}

\paragraph{Dimension and the role of properness.}
Even without properness, $E_{n,M}$ has dimension $n-1$. Indeed Theorem~\ref{real} gives the upper bound by polynomial images. For a graph with $a_i\ne0$, the nonzero minor in Theorem~\ref{codim} cannot vanish throughout the open half-space. The corresponding projection of the image contains an open set. The bound $\dim(\overline E\setminus E)\le n-2$ for $E=E_{n,M}$ now follows from semialgebraicity and \cite[Prop.~3.16]{coste}. These dimensions agree with Hausdorff dimension by finite smooth stratification, since each smooth stratum has its manifold dimension. Under properness we have the more specific localization on $P_+(J)\cup P_-(J)$, whose dimension is at most $n-2$ directly by polynomial parametrization.

\paragraph{Interpreting a zero distance.}
An interior exact fit certifies completion. If all exact fits lie on $J$, apply the sign test of Theorem~\ref{real} to those fits. In the last example of Section~7 the distance is zero at $(1,0)$, yet the only fit fails the sign test. At $n=2$ this also attains the dimension bound for missing points.
\newpage
\section{Relation to earlier results}
\paragraph{Orders along arcs.}
Koike and Parusi\'nski \cite[\S1.2]{koike} recall Fukui invariants recording orders along real analytic arcs, including sign restrictions. For a single excess $f_i(t,y)+h(t)-z$ the unrestricted problem is elementary here: set $y=0$ and $z=f_i(t,0)+h(t)-t^m$ for any positive $m$. The polynomial budget prevents this choice in general. Our sign condition also compares the two branches on opposite sides of zero.

\paragraph{Contact conditions and projections.}
Ein, Lazarsfeld and Musta\c{t}\u{a} \cite[Thm.~A]{elm} describe contact loci of ideals in arc spaces via a resolution. Our codimension is measured in the coefficients of a common translation after projecting away bounded-degree path coefficients. The rank computation in Theorem~\ref{codim} is specific to that projection. The semialgebraicity in Section~7 follows directly from Tarski--Seidenberg. Fichou and Fukui \cite[\S1]{ff} encode orders by truncating formal arcs. Here all path coefficients above $n$ must vanish even when testing through $M>n$. The contribution of Theorem~\ref{real} is the explicit domain before projection and the sufficiency of one additional coefficient even at a tie. It does not eliminate the existential path variables.

\paragraph{Interpolation and escape to infinity.}
Floater's conic construction \cite{floater} counts $2n$ contacts with multiplicities for odd degree. Kozak \cite[Thm.~1]{kozak} gives sufficient conditions for interpolation of $2n$ planar data points by a degree-$n$ parametric curve. Neither count is our one-point order $2n-1$ with fixed first coordinate. The gap exponent doubles that order by assumption. Jelonek and Laso\'n \cite[Def.~1.1]{jelonek} study non-properness sets of polynomial maps. Section~7 gives a threshold for this particular family of maps. Fukui and Tsuchiya \cite[Thms.~1.3, 1.8]{ft} describe non-proper values via Newton faces, with equality under a density hypothesis. Theorem~\ref{uniform} instead fixes one weighting and quantifies over the lower-weight terms. Its growth estimate uses compactness on the weighted unit sphere. The converse relies on being able to set those terms to zero.
\newpage
\appendix
\section{A direct derivation of Theorem 12}
This proof works with polynomial coefficients throughout. It uses neither the inverse-series criterion nor a choice of square-root branch. Write $G=g/a$ and use $\gamma,\delta,\eta,\theta$ and the explicit formulas for $A,B,C,W$ from Section~13. Put
\[
 F(X)=X^2-2AX^4-2BX^5+(7A^2-2C)X^6 .
\]
Direct multiplication through degree six gives
\[
 F\big(y+\tfrac{\gamma}{2}G(y)\big)=G(y)+O(y^7).
\]
A path $Y$ of order at least two with zero rows seven through twelve for $G$ therefore gives $X=Y+\tfrac{\gamma}{2}[G(Y)]_{\le6}$ with the same zeros for $F$. Conversely, given such $X$, set $Y=X-\tfrac{\gamma}{2}[F(X)]_{\le6}$. To verify the reverse implication write $D=G(Y)-F(X)$. Modulo $t^{13}$ the identity implies
\[
 D=F(X+\tfrac{\gamma}{2}D)-F(X).
\]
The right side is $D$ times a series with zero constant term, so $D=0$ modulo $t^{13}$. The transformations preserve order and are mutually inverse on solutions.

\paragraph{Direct elimination.}
Orders above three are impossible by the leading square. At order three the rows seven through nine successively force the coefficients at four, five and six to vanish. Row twelve then requires $A=0$, which suffices. Assume $A\ne0$. At order two divide $X$ by its leading coefficient $u\ne0$, replacing $(A,B,C)$ by $(\alpha,\beta,\chi)=(Au^2,Bu^3,Cu^4)$. Write
\[
 X/u=t^2+vt^3+wt^4+zt^5+\ell t^6,\qquad s=v^2 .
\]
Rows seven and eight of $F(X)/u^2$ yield $z=-vw$, $\ell=\alpha+sw-w^2/2$. The next three rows become
\begin{align*}
 R_9&=v(-6\alpha+2sw-3w^2),\\
 R_{10}&=-12\alpha s-6\alpha w-2\beta+3sw^2-w^3,\\
 R_{11}&=-v(8\alpha s+18\alpha w+10\beta+2sw^2-w^3).
\end{align*}
The last row satisfies
\[
 4R_{12}=-8\alpha s^2-24\alpha sw-36\alpha w^2-80\beta s-40\beta w
 -8\chi+4s^2w^2-4sw^3+w^4.
\]
\newpage
\subsection{Real roots and reconstruction}
\paragraph{A nonzero cubic coefficient.}
For $v\ne0$, the first two displayed rows on the previous page give
\[
 \alpha=w(2s-3w)/6,\qquad \beta=-w(s-2w)(4s+w)/2.
\]
Then $R_{11}=13v^3w(4s-9w)/3$. Since $\alpha\ne0$, $w=4s/9$. Consequently $R_{12}=0$ gives $\chi=2716s^4/2187$, with $\alpha=4s^2/81$ and $\beta=-80s^3/729$. These are exactly case III. Conversely, in III set $v=1$, $w=4/9$, $u=-20A/(9B)$ and recover $z,\ell$ as above. All choices are real.

\paragraph{An even polynomial.}
If $v=0$, set $x=w/u$. Rows ten and twelve reduce to
\[
 P_0(x)=x^3+6Ax+2B=0,\qquad Q_0(x)=4Ax^2+4Bx+W=0.
\]
Indeed $R_{10}/u^3=-P_0$ and $R_{12}/u^4=xP_0/4-21Q_0/8$. Any common root works with $u=1$. Expanding the Sylvester determinant gives
\[
 A^2\det\begin{pmatrix}
 1&0&6A&2B&0\\
 0&1&0&6A&2B\\
 4A&4B&W&0&0\\
 0&4A&4B&W&0\\
 0&0&4A&4B&W
 \end{pmatrix}=Z.
\]
The determinant vanishes exactly for a common complex root: a row dependence is a polynomial relation between the cubic and quadratic with multiplier degrees at most one and two, respectively. Such a relation exists exactly when they have a nonconstant common factor.

If there is a common nonreal root, its conjugate also occurs. Write $S,T$ for their sum and product. The third cubic root is $-S$. Comparing both polynomials with their factorizations gives
\[
 T-S^2=6A,\qquad ST=2B,\qquad B=-AS,\qquad W=4AT .
\]
If $S\ne0$, then $T=-2A$, $S^2=-8A$ and $S^2-4T=0$, impossible for a nonreal pair. Hence $S=B=0$, $T=6A>0$ and $W=24A^2$. Conversely these values give precisely the nonreal pair $x^2=-6A$ in the common factor. Cases I and III are excluded there. This recovers the stated real exception. \hfill$\square$

\medskip
\noindent\textbf{Reproducibility.} The supplementary files include exact checks and a rational degree-six classifier. Run \texttt{python3 anc/replay.py} with Python 3.12 and SymPy 1.14.0. The proofs do not rely on sampled tests.

\noindent\textbf{AI disclosure.} OpenAI models were used extensively to develop arguments, draft and revise the manuscript, and write and run the verification code.

\begingroup\small
\begin{thebibliography}{10}
\bibitem{floater} M. S. Floater. An $O(h^{2n})$ Hermite approximation for conic sections. \emph{Computer Aided Geometric Design} 14 (1997), 135--151.
\bibitem{flex} L. Bus\'e, C. D'Andrea, M. Sombra and M. Weimann. The geometry of the flex locus of a hypersurface. arXiv:1804.08025 (2018).
\bibitem{koike} S. Koike and A. Parusi\'nski. Blow-analytic equivalence of two variable real analytic function germs. arXiv:0710.1046.
\bibitem{elm} L. Ein, R. Lazarsfeld and M. Musta\c{t}\u{a}. Contact loci in arc spaces. arXiv:math/0303268.
\bibitem{coste} M. Coste. \emph{An Introduction to Semialgebraic Geometry}. Rennes, 2002.
\bibitem{kozak} J. Kozak. On planar polynomial geometric interpolation. arXiv:2012.01049.
\bibitem{jelonek} Z. Jelonek and M. Laso\'n. Quantitative properties of the non-properness set of a polynomial map. arXiv:1411.5011.
\bibitem{stacks} The Stacks Project Authors. Hilbert Nullstellensatz. Tag 00FS, \texttt{https://stacks.math.columbia.edu/tag/00FS}.
\bibitem{ff} G. Fichou and T. Fukui. Motivic invariant of real polynomial functions and Newton polyhedron. arXiv:1009.1611.
\bibitem{ft} T. Fukui and T. Tsuchiya. Properness of polynomial maps with Newton polyhedra. \emph{Arnold Mathematical Journal} 9 (2023), 205--221. DOI 10.1007/s40598-022-00205-2.
\end{thebibliography}\endgroup
\end{document}